\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm,top=22mm,bottom=21mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxtext,newpxmath,microtype}
\usepackage{xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{182F43}
\definecolor{sea}{HTML}{006660}
\definecolor{copper}{HTML}{AC4B1E}
\definecolor{blue}{HTML}{3655AB}
\usepackage[unicode,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={Distant targets and weak magnetic fields in the FK-Ising model},pdfauthor={K. Hübner},pdfsubject={Mathematical physics}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{11pt plus 2pt minus 1pt}{5pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt minus 1pt}{4pt}
\titlespacing*{\paragraph}{0pt}{7pt}{.6em}
\newtheorem{theorem}{Theorem}

\allowdisplaybreaks[1]
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 1pt}
\thispagestyle{plain}
\noindent{\LARGE\color{ink}\bfseries Distant targets and weak magnetic fields\\in the FK--Ising model\par}
\vspace{10pt}
\noindent{\large\bfseries K. H\"ubner}\quad
{\small\href{mailto:k.a.huebner@web.de}{k.a.huebner@web.de}
\quad\textbar\quad
\href{https://orcid.org/0009-0001-6425-9527}{ORCID 0009-0001-6425-9527}}\par
\vspace{6pt}
\begin{abstract}
We prove that the local structure of a critical FK--Ising cluster selected by a distant connection is independent of the shape and size of the target. On the nearest-neighbour lattice \(\mathbb Z^d\), \(d\ge2\), the coupling may approach criticality from either side while an arbitrary nonempty target recedes to infinity. Conditioning the root cluster to hit the target gives the incipient infinite cluster, and moving the root by a fixed distance changes the hit probability by a factor tending to one. The same conclusions hold when the lattice and its couplings are altered outside growing boxes. On finite networks approaching the lattice, we also classify the local laws of the lattice edges conditioned on the root connecting to a ghost vertex that represents a nonnegative magnetic field. As the root magnetization tends to zero, each limiting law is a unique mixture of critical point-conditioned laws and the incipient infinite cluster, and every such mixture occurs. A vanishing uniform field selects the incipient infinite cluster for every joint approach to criticality. The proof compares random currents on a sequence of annuli and uses local reflections to remove the remaining dependence on the target. It assumes no critical exponents.
\end{abstract}

\section{What selects a large critical cluster?}

At the critical coupling of the nearest-neighbour Ising model on \(\mathbb Z^d\), \(d\ge2\), the zero-field FK cluster of a given site is almost surely finite. To study a very large cluster near that spin, one can require it to reach a distant site, cross the boundary of a box or connect to a region of weak magnetic field. The first experiment favours paths to a specified endpoint. In the second, a cluster can reach many endpoints but counts only once. The third weights the cluster through the field it encounters. We ask when these different selections give the same view of the cluster near its starting point.

For spins \(\sigma_u\in\{-1,1\}\) on a finite graph \(D=(V,E)\), use the dimensionless Hamiltonian
\[
 -\beta\mathcal H(\sigma)
 =\sum_{\{u,v\}\in E} K_{uv}\sigma_u\sigma_v+\sum_{v\in V}h_v\sigma_v .
\]
Each bond occurs once and \(K_{uv}\ge0\). At zero field the free Fortuin--Kasteleyn (FK) measure assigns a set of open edges \(\omega\) probability proportional to
\[
  2^{k(\omega)}\prod_{e\in\omega}(e^{2K_e}-1),
\]
where \(k\) counts components including isolated vertices. Equivalently, given the spins, open each equal-spin edge independently with probability \(1-e^{-2K_e}\) and close every other edge. Assigning independent fair signs to the open clusters recovers the spin law.

On \(\mathbb Z^d\), \(d\ge2\), we use nearest-neighbour bonds of common coupling \(K\), write \(K_c\) for the critical coupling and denote the infinite-volume free FK law by \(\phi_K\). Distances use the maximum norm, and \(Q_r(x)=x+([-r,r]^d\cap\mathbb Z^d)\), \(Q_r=Q_r(0)\). Local convergence means convergence on every event determined by a fixed finite set of edges. Write \(\mathcal I_x\) for the incipient infinite cluster (IIC) law obtained by conditioning \(\phi_{K_c}\) on \(x\leftrightarrow z\) and sending \(|z|\) to infinity. We construct this law in the proof.

\begin{theorem}[Distant targets]\label{targets}
Let \(K_n\to K_c\) and let \(T_n\) be deterministic nonempty subsets of \(\mathbb Z^d\) escaping every fixed box. Write \(p_n(x)=\phi_{K_n}(x\leftrightarrow T_n)\). For every fixed \(x\),
\[
 \frac{p_n(x)}{p_n(0)}\ \longrightarrow\ 1,\qquad
 \phi_{K_n}(\,\cdot\mid x\leftrightarrow T_n)\ \longrightarrow\ \mathcal I_x
 \quad\text{locally}. \tag{1}
\]
The sets may be infinite. There is no restriction on the distance to the target relative to the correlation length.

The same assertions hold for the free zero-field FK laws on finite ferromagnetic networks \(D_n\) with the following properties. Each contains a copy of \(Q_{r_n}\) with \(r_n\to\infty\). At every vertex of \(Q_{r_n-1}\) the incident edges are precisely its lattice edges. On each fixed lattice edge the coupling tends to \(K_c\). Elsewhere the graph and its finite nonnegative couplings are arbitrary. Write \(\phi_n\) for the corresponding FK law and set \(p_n(x)=\phi_n(x\leftrightarrow T_n)\). The targets in \(D_n\) escape every fixed cube and \(p_n(0)>0\) eventually.
\end{theorem}

For example, the exterior can contain periodic connections or vertices wired together by identification. A magnetic field can also be represented by an extra vertex. In Section~8 we show that a uniform field tending to zero selects the same IIC, even as the temperature varies. Theorem~2 in Section~9 answers the converse question for spatially varying fields. It identifies exactly which part of the limiting law is due to the field at each fixed site.

\subsection{Relation to earlier constructions}

Panis \cite[Theorems 1.1, 1.2 and 3.1]{P} constructed the FK--Ising IIC in \(d\ge3\) by distant-point and susceptibility conditioning and obtained the associated current law. In particular, the estimates in \cite[(3.5)--(3.7)]{P} allow the homogeneous coupling to approach criticality from below as a single point recedes. Sprinkling transfers this joint limit to FK. In two dimensions Cai, Guo, Li and Zeng \cite[Appendix A, especially Lemmas A.2 and A.5]{CGLZ} give point and fixed-shift results in a study of capacity. Their planar construction covers a wider range of cluster weights. Li, Mei and Xia \cite[Appendix A]{LMX} also relate three-dimensional capacity to the point-conditioned IIC. We retain cluster weight two throughout.

The two questions about box boundaries and supercritical infinite clusters in \cite[Section 1.4.1]{P} were treated for \(d\ge3\) in \cite{H}, which also allowed bounded unions of moving half-spaces. In independent percolation, Chatterjee, Chinmay, Hanson and Sosoe \cite[Theorem 1.1]{CCHS} proved a robust construction with distant targets and forbidden sets in high dimensions. For the dependent model considered here, the new step is to treat arbitrary exterior networks with only local control of the couplings. The disintegration over previously revealed clusters and the estimate for a retained window already appear in \cite[Section 2.2, (8)--(9)]{H}. The uniform singleton limit proved here applies in the irregular domains left by this exploration, however many clusters it reveals. We also obtain a classification for fields whose effect near the root remains comparable to the magnetization.

\subsection{Proof strategy and reduction to finite networks}

A single distant endpoint suffices if its effect can be controlled uniformly over the exterior. Sections~2 and 3 obtain identities and moment bounds for visits of two random currents to large annuli. Section~4 uses an average over distant endpoints as a reference and shows that every candidate limit contains a common part. Section~5 transfers this comparison to a single current. The local reflection estimate of Section~6 enters twice. Applied to the original laws, it supplies the uniform bound needed in Section~4. Applied to the positive remainders, it proves that the common part exhausts every limit. The estimate itself uses only the source and local reflection identities. Section~7 completes the proof of Theorem~1 by ordered exploration.

To deduce the lattice result from the finite one, fix \(n\) and exhaust by finite free cubes with the targets restricted to each cube. Hit probabilities converge by domain monotonicity and approximation from below by paths confined to a fixed intermediate cube. The same approximation works for intersections with a cylinder, since the error is bounded by the probability of a hit missed inside the intermediate cube. For the first \(n\) roots and cylinder tests of a countable enumeration choose the errors at most \(p_n(0)/n\), with approximating radius at least \(n\). Positive association with a fixed lattice path bounds \(p_n(x)/p_n(0)\) above and below by positive constants depending on \(x\) for large \(n\). The errors therefore vanish after conditioning.

\subsection{Critical input}

Write \(G(x)=\langle \sigma_0\sigma_x\rangle_{K_c}\), with \(G(0)=1\). We use critical uniqueness and nonpercolation from \cite[Corollary 1.4]{ADS} in \(d\ge3\) and \cite[Theorems 2 and 8]{DST} in \(d=2\), together with the usual free and wired comparison \cite[Section 2]{H}. Indeed the wired probability that a given site belongs to an infinite cluster is the plus magnetization. Its vanishing also gives equality of the extremal spin states by monotone coupling. For bulk identification see also \cite{Bod,Rao}. In particular \(G(x)\to0\) as \(|x|\to\infty\). With \(g(r)=G(re_1)\) we need only
\[
 g(r)\gtrsim r^{1-d},\qquad g(d|y|)\le G(y)\le g(|y|). \tag{2}
\]
The axis comparisons and monotonicity of \(g\) are the Messager--Miracle-Sol\'e inequalities \cite[Proposition 5.1]{ADC}. The finite-set criterion of Duminil-Copin and Tassion \cite[Section 2]{DT} gives
\[
 1\le\sum_{\substack{u\in Q_r,\ v\notin Q_r\\ u\sim v}}
       (\tanh K_c) G_{Q_r,K_c}(0,u).
\]
Here the correlation on the right has free boundary conditions. A strict reverse inequality would persist above \(K_c\) by finite-volume continuity. Apply domain monotonicity and the axis comparison at the inner ends of the crossing edges to obtain (2). The implicit constants in \(\lesssim\) and \(\asymp\) are independent of scale.

\section{What the local law remembers about a distant hit}

For a finite graph \(D\), write \(G_D(A)\) for its spin moment at an even set \(A\). In particular \(G_D(xy)=G_D(x,y)=\langle\sigma_x\sigma_y\rangle_D\). Juxtaposing labels in a source set means symmetric difference. A cylinder test depends on finitely many edges. A current assigns counts \(n_e\) with weight \(\prod_e K_e^{n_e}/n_e!\) and sources at odd-degree vertices. Its mass at \(A\), divided by vacuum mass, is \(G_D(A)\). The parity law has weight \(\prod_e t_e^{b_e}\) at the specified sources, \(b_e=n_e\bmod 2\), \(t_e=\tanh K_e\). Given parities, counts are independent with their parity-restricted factorial weights. For background on currents see \cite{D}. For a finite local edge set \(H_0\) and its odd vertices \(\partial H_0\), toggling gives
\[
 w_{H_0}(b)=\prod_{e\in H_0} t_e^{1-2b_e},\qquad
 \mathbb E_D^A w_{H_0}=G_D(A\mathbin{\triangle}\partial H_0)/G_D(A).
 \tag{3}
\]
All toggles are in eventually positive local couplings. These functions form a basis on each fixed parity window. Conditional count tails there are uniformly factorial. Suppress terms of zero source mass throughout.

In any domain containing an intact large inner cube, the local even moments are squeezed between free and fully wired moments on that cube. For the upper bound increase exterior ferromagnetic edges and identify the boundary spins. For the lower bound delete the exterior. Thus, taking \(n\to\infty\) before the cube radius tends to infinity, local moments converge to their critical values uniformly over admissible exteriors. The corresponding FK squeeze applies to increasing cylinder events, which determine local laws. In particular every \(p_n(x)\to0\) by first imposing exit from a fixed cube and then using critical nonpercolation. By (3), vacuum and fixed-pair current laws converge locally in total variation, since any fixed pair has a positive path lower bound. Write \(\eta,\eta_{xy}\) for the respective limits. Sprinkling the vacuum as at the end of Section~6 yields critical FK, so its support has only finite components. For a fixed path \(P\) between \(x,y\), tilt the vacuum parity law by \(w_P/G(y-x)\), toggle that path and resample its counts with the new parities. The finite identity and exhaustion give \(\eta_{xy}\). A bounded tilt and a finite change of edges preserve absence of infinite components, hence parity forces a finite path between the sources.

\paragraph{A single target.} For the moment suppose there is only one target \(z=z_n\). We reduce general targets to this case in Section~7. Write \(D=D_n\) for the finite network and \(p_n(x)=G_D(xz)\). Pass along an arbitrary subsequence to further limits \(a_x=\lim p_n(x)/p_n(0)\) for all fixed \(x\). By positive association and local spin convergence,
\[
 G(x)\le a_x\le 1/G(x),\qquad a_0=1.
\]
We must rule out any spatial variation.

At root \(x\) take two independent currents of sources \(xz,\varnothing\).
Extract first-current limits \(\lambda_x\) for all roots by the local tail bound. The second current converges independently to \(\eta\) by the uniform cube squeeze. Let \(\mu_x\) be the law of the total counts \(N\) under \(\lambda_x\otimes\eta\), and \(\nu_x\) its counterpart for \(\alpha_x\otimes\eta\). Here \(\alpha_x\) will be constructed in Section~4 by averaging critical fixed-pair laws. Statements about that reference in Sections~2--3 follow by the averaging argument specified at the start of Section~4.

Let \(I_y\) indicate connectivity from \(x\) to \(y\) in \(N\), with root \(x\) understood. Switching the two colours of labelled copies along a path from \(x\) to \(y\) yields for any bounded total-count cylinder \(F\)
\[
 \mu_x(I_yF)=G(y-x)\frac{a_y}{a_x}
     (\lambda_y\otimes\eta_{xy})[F(n_1+n_2)]. \tag{4}
\]
Before division by \(p_n(x)\), the switched mass has factor \(G_D(yz)G_D(xy)\) with current sources \(yz,xy\). The reverse connection is forced. This is the experiment rooted at \(y\) with an extra fixed-pair factor. To justify connectivity in the limit, perform the switch with failure of a path inside \(Q_M\) as the test. The limsup mass of connections missed by this restriction is at most \(G(y-x)(a_y/a_x)\eta_{xy}(x\not\leftrightarrow y\text{ inside }Q_M)\), which tends to zero. This also applies to the reference experiment.

We need one weighted version of local decorrelation. For any fixed edge window \(H_1\),
\[
 a_y\|\lambda_y-\eta\|_{\mathrm{TV},H_1}\to0\qquad (|y|\to\infty).
 \tag{5}
\]
For \(H_0\subseteq H_1\), put \(A=\partial H_0\) and take \(y\) outside the window. By switching,
\[
 0\le G_D(Ayz)-G_D(A)G_D(yz)
 \le\sum_{i\in A}G_D(yi)\sum_{j\in A\setminus\{i\}}G_D(jz).
\]
Indeed in the double-current mass \(Ayz,\varnothing\) the difference requires \(y\) separate from \(z\). Switch \(y\) with a reached \(i\), then bound the remaining moment by pairing \(z\) with some \(j\) and dropping the remaining spin moment. Divide by the common \(p_n(0)\) and let \(n\to\infty\). The resulting bound on \(a_y|\lambda_y(w_{H_0})-\eta(w_{H_0})|\) is \(\sum_iG(y-i)\sum_{j\ne i,\ j\in A}a_j\). The parity basis and conditional count laws prove (5).

\section{One annulus at a time in every dimension}

We need a second moment bound for visits to an annulus before we know that different roots have comparable hit probabilities. We use the two-visit bound of Aizenman and Duminil-Copin \cite[Appendix A, (A.11)]{ADC}. The exact correction in Huang \cite[Section 2.2, (10)]{HB} and \cite[(2.7)]{HC} gives a short finite-graph proof in the generality needed here. We include the proof and use only the upper bound.

Pair a current of sources \(a,b\), where \(a\ne b\), with an independent vacuum. Write \(C\) for the component of \(a,b\) in the sum. In the following calculation \(G\) denotes the pair function of the finite graph. Put \(B=G_{D-C}(u,v)\), zero if either mark is missing even for repeated marks. Switching on the event \(u\leftrightarrow v\) gives
\[
 G(a,b)\left[\Pr(u,v\in C)+\mathbb E B^2\right]
    = G(u,v)\langle\sigma_a\sigma_b\sigma_u\sigma_v\rangle .
\]
Indeed, off \(C\) the two remaining currents are vacua, giving the square. In the switched law the second current connects \(u,v\) automatically. Also \(J=G(a,b)(G(u,v)-\mathbb E B)\) is the connected four-mark mass in the \(ab,uv\) pairing. This follows by assigning sources \(uv\) to the second current off \(C\). The three products of pair correlations sum to the four-spin moment plus \(2J\), by switching and counting compatible pairings in the total. Substitute and expand the square to get
\[
 G(a,b)\Pr(u,v\in C)=G(u,v)
   [G(a,u)G(b,v)+G(a,v)G(b,u)]-G(a,b)\mathbb E(G(u,v)-B)^2 .
\]
Repeated sources are counted with multiplicity. Discarding the square and using the localization after (4) at \(a=x,b=z_n\) proves
\[
 \mu_x(I_u I_v)\le G(u-v)
 [G(u-x)a_v+G(v-x)a_u]/a_x .                                      \tag{6}
\]
Here and below \(G\) again denotes the critical lattice function. The same bound holds for \(\nu_x\) with all ratios one. Dropping the connectivity test immediately after the first switch would leave an extra term \(G(u-v)^2\). It would defeat the next argument in high dimensions.

Set \(D_*=128d\). There are arbitrarily large dyadic \(R\) for which \(R^{d-1/2}g(D_*R)\) is a new maximum over dyadic radii up to \(R\), since (2) makes this sequence unbounded. Along these radii write
\[
 A_R=\{y:R\le |y|\le20R\},\qquad \gamma_R=g(D_*R).
\]
For \(s=R,R/2,\ldots,1\), the record inequality gives
\(s^d g(D_*s)\le(s/R)^{1/2}R^d\gamma_R\).
Summing on shells \(D_*s\le |u|<2D_*s\) and adding the finitely many central sites yields
\[
 \sum_{Q_{40R}}G(u)\le C R^d\gamma_R,\qquad
 G(y-x)\asymp\gamma_R\quad(y\in A_R,\ x\text{ fixed}).              \tag{7}
\]
For the lower bound on the shell use \(d|y-x|\le D_*R\) for large \(R\). For the upper bound use \(|y-x|\ge R/2\) and a fixed dyadic number of steps back in the record inequality so that \(D_*s\le R/2\). The core contribution is harmless since \(R^d\gamma_R\gtrsim R\).

Take \(b_R(y)=1_{A_R}(y)\) and put
\[
 D_R^x=\sum_y b_R(y)G(y-x),\qquad
 U_R^x=(D_R^x)^{-1}\sum_y b_R(y)I_y,\qquad
 M_R=\sum_y b_R(y)G(y)a_y.
\]
Then \(D_R^x\asymp R^d\gamma_R\to\infty\), and \(D_R^x/D_R^0\to1\) by translating the shell. Its symmetric difference with the translated shell has \(O_{d,x}(R^{d-1})\) points, each with \(G\le C_d\gamma_R\) by the same record bound. For any \(v\in A_R\),
\(\sum_{u\in A_R}G(u-v)G(u-x)\le C R^d\gamma_R^2\).
Consequently (6) gives
\[
 \mu_x((U_R^x)^2)
 \le C_x\,M_R/D_R^0.                                               \tag{8}
\]
At root zero the mean is \(M_R/D_R^0\). Jensen first bounds that mean uniformly, then (8) bounds the second moments at every fixed root. Setting all ratios equal to one gives the reference bound. All limits below involving these weights use this sequence of radii.

\section{A common positive part in every rooted law}

Choose a common sequence of record radii \(S\) along which, for every fixed \(x\),
\[
 \alpha_x^S=\frac{1}{D_S^x}\sum_{z\in A_S}G(z-x)\eta_{xz}\longrightarrow\alpha_x
\]
locally, by factorial tails and diagonal extraction. Make this choice once, independently of any varying graph sequence. Shifting the shell by \(x\) changes \(O_{d,x}(S^{d-1})\) sites, each with \(G\le C_d\gamma_S\) by the same record bound, so \(D_S^x/D_S^0\to1\).

Write \(\nu_x\) for the total of \(\alpha_x\) and an independent vacuum. For fixed \(y\), sum the fixed-pair switches with weights \(G(z-x)\). After division by \(D_S^x\), the switched side is
\[
 G(y-x)\frac{D_S^y}{D_S^x}(\alpha_y^S\otimes\eta_{xy})[F(n_1+n_2)].
\]
Use the same missed-path bound as in (4), uniform in \(S\) after summation. The fixed-pair switches themselves follow by free exhaustion and the same bound. For (5), fixing \(y\) off the window and summing the inequality of Section~2 for \(A=\partial H_0\) gives
\[
 D_S^y\left|\alpha_y^S(w_{H_0})-\eta(w_{H_0})\right|
 \le\sum_{i\in A}G(y-i)\sum_{j\in A\setminus\{i\}}D_S^j .
\]
Divide by \(D_S^y\) and let \(S\to\infty\) before sending \(|y|\to\infty\). The ratios on the right tend to one for each fixed mark. The same summation of the two-visit bound gives (6) with unit ratios. For (12), sum the equality of unnormalized fixed-pair folded masses and use \(D_S^{x'}/D_S^x\to1\). These arguments establish all reference identities with ratios one. 

From now on \(R\) runs through the record subsequence just chosen for \(S\), or a further subsequence. In (4) for the reference, (5) permits replacing the moving first law \(\alpha_y\) by \(\eta\) on the support of a fixed test. The resulting average over \(y\) is exactly \(\eta\otimes\alpha_x^R\) on totals. Hence for each bounded cylinder \(F\),
\[
 \nu_x(U_R^x F)\longrightarrow \nu_x(F).\tag{9}
\]
No convergence of individual distant-pair laws has entered.

\textbf{Uniform upper bound before comparison.} Apply the folding argument to \(a_x\lambda_x\) itself, using no subtraction. Almost every current has the single source \(x\), so the argument for (14) gives
\[
 a_x\le C_d R^{-d}\sum_{A_R}a_y\le C_d M_R/(R^d\gamma_R)\le C
\]
for each fixed \(x\) and sufficiently large records. Jensen at the origin in (8) gives the last bound. All constants are independent of \(x\). Only the threshold for \(R\) depends on it. This proves \(\sup_x a_x\le C\) without the residual comparison.

\textbf{Comparison and closure.} Set \(m=\inf_x a_x\) and take a subsequence with \(M_R/D_R^0\to b\). For each fixed \(x\) take a further weak \(L^2(\mu_x+\nu_x)\) limit \(f\) of \(U_R^x\). This extraction is possible by (8) and the reference bound. Test weak convergence against \(F\,d\mu_x/d(\mu_x+\nu_x)\) and its analogue for \(\nu_x\), both bounded for bounded \(F\). Put \(\xi_x=f a_x\mu_x\). For nonnegative bounded cylinder \(F\), use (4) and (5) to obtain
\[
 \xi_x(F)=\lim_R \frac{1}{D_R^x}
 \sum_{y\in A_R}G(y-x)a_y
 (\eta\otimes\eta_{xy})[F(n_1+n_2)].
\]
Replacing \(a_y\) by \(m\) or \(C\) brackets this between \(m\nu_x(F)\) and \(C\nu_x(F)\). The monotone class theorem extends the inequalities from the cylinder algebra to all measurable sets. Weak closure of the positive cone gives \(f\ge0\), and the reference limit yields \(f\nu_x=\nu_x\), hence \(f=1\) almost everywhere under \(\nu_x\). Thus \(\xi_x\) is supported on \(\{f=1\}\) and is the restriction of \(a_x\mu_x\) there. In particular \(m\nu_x\le\xi_x\le a_x\mu_x\).

There is no need for a coordinatewise variation estimate or equality of the masses of \(\xi_x\) at different roots. For each fixed \(x\), (7) gives a common \(c_d>0\) once \(R\) is sufficiently large relative to \(x\). Therefore
\[
 a_x-m\ \ge\ \xi_x(1)-m
 =\lim_R\frac{\sum_{A_R}G(y-x)(a_y-m)}{D_R^x}
 \ \ge\ c_d(b-m).
\]
Take the infimum in \(x\) to get \(b=m\). We have proved the two assertions
\[
 a_x\mu_x\ge m\nu_x,\qquad
 \sum_{y\in A_R}G(y)(a_y-m)=o(D_R^0) . \tag{10}
\]
All limits here use the chosen shell subsequence. One such sequence is sufficient. Until this point, \(m=0\) is allowed.

\section{Lifting the order from total counts to the first current}

Convolution with an independent vacuum cannot simply be cancelled in an inequality of measures. Here the two laws share a probabilistic rule for recovering the first counts from their sum.

Given both currents, label the total copies independently over edges by a uniform permutation. Given their total, each allocation with the prescribed sources is equally likely in finite volume by the factorial weights.

Fix a window \(H\) and \(Q_L\) containing it. Given the total \(N\), average over all even subsets of the labelled copies inside \(Q_L\), toggling their two colours. Conditional on the full finite-volume total each toggle preserves the allocation law by factorial cancellation. For fixed \(L\) the resulting identity for any bounded local test passes to the limit by local total variation of the two currents with independent uniform labels. The same identity passes to the reference law by fixed-pair exhaustion, averaging over a finite shell and then local convergence.

Let \(V_L(N,H)\) be the projection of that finite group onto the copies in \(H\). A uniform element projects uniformly since all fibres have equal size. The averaged vacuum allocation on \(H\) is uniform on the coset of \(V_L\) through the original allocation. This coset is \(V_L\) whenever every vacuum component meeting \(H\) stays inside \(Q_L\), since their union is a finite even witness. For a nonnegative bounded function \(f\) of first counts in \(H\), define \(k_L(N)\) to average \(f\) on complements of uniform elements of \(V_L\). It is a nonnegative bounded cylinder function. Thus
\[
 |\lambda_x(f)-\mu_x(k_L)|,\quad |\alpha_x(f)-\nu_x(k_L)|
 \le 2\|f\|_\infty\,\eta(\text{a vacuum component meeting }H\text{ exits }Q_L).
\]
The right side tends to zero by nonpercolation. Apply (10) to \(k_L\) and send \(L\to\infty\). Thus, by extension from cylinders,
\[
 \rho_x=a_x\lambda_x-m\alpha_x\ge0,\qquad h_x=\rho_x(1)=a_x-m . \tag{11}
\]
The first current may have any number of ends.

\section{A reflection argument eliminates the residual}

We need an inequality for the difference in (11). Subtracting separate upper bounds for its two terms would be invalid. Instead we transfer an exact local symmetry to the difference first. The argument adapts Goel \cite[Lemma A.13, (A.23)]{Goe} to a family of positive measures with a moving source. Only elementary finite folding is used.

For an integer level \(j>0\) and a vector \(v\) equal to a signed coordinate vector or the sum of two signed coordinate vectors on distinct axes, reflect in the plane \(v\cdot(y-x)=j\). This reflection preserves the lattice. It sends \(x\) to \(x'=x+2jv/|v|_2^2\). Choose \(j\le L\), let \(E\) consist of the edges inside \(Q_L(x)\) and their reflected images, and keep the labels of each pair of reflected edges. Fold the paired edges onto the side containing \(x\), adding counts over the two edges. Edges in the plane are left alone. Let \(B(v,j,x,L)\) be the event that the folded counts contain a path from \(x\) to the plane. It is determined by the finite edge set \(E\) and contains the event of such a path in the unfurled cube. There are no edges jumping across the plane since each step changes the level by at most one.

We claim
\[
 \rho_x(B(v,j,x,L))=\rho_{x'}(B(v,j,x,L)). \tag{12}
\]
To see this first fix any folded totals on \(E\) allowing the path. Label copies over each reflected pair and select a simple path to its first point in the plane and one copy per path edge from folded data alone. Exchange the sides of the selected copies. This involution toggles parity precisely at \(x,x'\), including when the last step lands on the fixed plane. It keeps all exterior data and folded totals. In the finite singleton experiment the mass of a first current with sources \(xz\), divided by the vacuum mass and by \(p_n(0)\), is \(p_n(x)/p_n(0)\) times its conditional law. The same denominator applies to \(x'\). After distributing labels uniformly the weight per reflected pair with total \(k\) and counts \(b,k-b\) is \(K_e^b K_{e'}^{k-b}/k!\). Thus for homogeneous local couplings the two masses agree. The absolute log ratio is at most the path length times \(\max_e|\log K_e-\log K_{e'}|\) over reflected pairs (writing \(e'\) for the mirror edge). This tends to zero uniformly in the labels on the fixed box. The exterior need not be symmetric. Pass to the limit at these fixed totals and then sum over them. This proves the identity for \(a_x\lambda_x\) and \(a_{x'}\lambda_{x'}\). The same proof summed over critical shell targets, with \(D_R^{x'}/D_R^x\to1\), proves it for the two reference measures. Applying the identity for the original family \((a_x\lambda_x)_x\) in the next two paragraphs, with \(h_x\) replaced by \(a_x\), justifies the preliminary upper bound in Section~4. Linear subtraction gives (12).

Under \(\rho_x\) the current reaches each fixed shell about \(x\), up to a null set. Indeed its local source set consists of \(x\) alone, so the component cannot be finite. For any prescribed proper linear subspace \(V\subset\mathbb R^d\), follow a path to its first displacement \(w\) of maximum norm \(L\). Choose a signed coordinate vector \(e\) with \(e\cdot w=L\). The normals \(e\) and \(e+e_i'\) for the other \(d-1\) axes signed toward \(w\) are independent and all give dot product at least \(L\). One lies outside \(V\). For every integer \(L/2\le j\le L\) the path therefore witnesses at least one of the corresponding folded events. By (11)--(12) and a union bound,
\[
 h_x\le\frac{2}{L}
 \sum_{v\notin V}\sum_{j=\lceil L/2\rceil}^L h_{x+2jv/|v|_2^2},
\]
where \(v\) runs through the fixed finite list of normals, excluding those in \(V\). Apply this inequality \(d\) times at the same scale, excluding the span of previously used normals each time. For each fixed ordered list of independent normals the endpoint determines all levels uniquely. The endpoint lies in \(Q_{2dL}(x)\). We obtain
\[
 h_x\le C_d L^{-d}\sum_{y\in Q_{2dL}(x)}h_y. \tag{13}
\]
We also need a shell version. Start with level scale \(8L\), then take \(\lfloor L/(2d)\rfloor\) for each of the other \(d-1\) steps. The first displacement is between \(4L\) and \(16L\), and the rest have total maximum-norm length at most \(L\). Thus for all sufficiently large \(L\) depending on \(x,d\),
\[
 h_x\le C_d L^{-d}\sum_{y\in A_L}h_y,\qquad A_L=\{L\le |y|\le20L\}.
 \tag{14}
\]

Take \(L=R\) on the record sequence. From (7), (10) and (14),
\[
 h_x\le \frac{C_d}{R^d\gamma_R}\sum_{y\in A_R}G(y)h_y
       =o(1).
\]
Thus \(h_x=0\) for each fixed \(x\). As \(a_0=1\), we have \(m=1\) and \(\lambda_x=\alpha_x\) by (11). The subsequence was arbitrary. Sprinkling the first current by independent Bernoulli edges of probabilities \(1-e^{-K_e}\) on top of its positive support gives precisely FK conditioned on \(x\leftrightarrow z\), by the prescribed-source coupling \cite[Theorem 3.2]{ADTW}. The vacuum case is due to Lupu and Werner \cite{LW}. For completeness, on any finite network, given the odd edges of a current, an even edge remains closed after sprinkling with probability \(e^{-K_e}/\cosh K_e=1-t_e\). Thus the open graph has weight proportional to \(\prod_{e\ {\rm open}}t_e\prod_{e\ {\rm closed}}(1-t_e)\) times the number of parity patterns within it with sources \(xz\). This number is zero if \(x,z\) are disconnected and otherwise \(2^{|E_{\rm open}|-|V|+k}\), where \(k\) counts the open components, including isolated vertices. The resulting FK edge odds are \(2t_e/(1-t_e)=e^{2K_e}-1\), as required. The construction passes to the limit on each fixed window. This proves the singleton assertion. At criticality every sequence of distant points can be approximated in finite boxes as in Section~1. The conclusion therefore identifies the reference with the established point law and gives \(G(z-x)/G(z)\to1\) for each fixed \(x\).

\section{Every nonempty distant set}

The singleton result is sequentially uniform over all admissible choices of exterior networks and target vertices. If an error stays bounded below on some such choices with intact radii tending to infinity and couplings converging locally, those choices themselves provide a contradicting sequence.

Order the targets \(z_1,\ldots,z_l\). For each \(j\) expose the full FK clusters of earlier targets and let \(D_j\) be the remaining graph. Its conditional law is free since all edges to exposed clusters are closed. Give absent endpoints zero contribution. Disintegrating according to the first target in the cluster of \(x\) gives
\[
 p_n(x)=\sum_j\mathbb E G_{D_j}(xz_j), \tag{15}
\]
where each expectation uses the \textbf{unconditional} exposure. After division by \(p_n(x)\) the summands are the history weights given a hit. For any vertex set \(W\) the chance under those weights that \(W\not\subseteq D_j\) is at most \(\sum_{b\in W}p_n(b)\). Indeed an earlier target removing \(b\) belongs to a second hitting cluster. Expose the root cluster first in the original network. On its complement the conditional probability of a hit from \(b\) is bounded by the original \(p_n(b)\) by free domain monotonicity. Integrate on the event of a hit from \(x\) and divide. This estimate has no dependence on the number of targets.

Choose a slowly growing cube \(W_n\) inside the intact region such that \(\sum_{b\in W_n}p_n(b)\to0\), possible since every fixed-site hit probability vanishes. Restrict (15) to histories retaining \(W_n\). The relative loss tends to zero separately for roots \(0,x\). Slow the growth of \(W_n\) further so that all its internal bonds have positive coupling. Both roots lie in the same positive-coupling subgraph there for large \(n\), so either both summands vanish or the singleton ratio is \(1+o(1)\) uniformly over retained histories. This proves the ratio limit. In every retained positive summand the local conditioned law is the singleton law in \(D_j\) and tends uniformly to \(\mathcal I_x\) on each fixed cylinder. The exposed edges lie outside the test window. Averaging proves the conditional convergence and completes the proof of Theorem~1.\hfill\(\square\)

\section{Magnetic fields, finite sets and limits of the statement}

\subsection{A vanishing uniform field selects the IIC}

Return to the same finite networks before adding fields, now with arbitrary nonnegative magnetic fields \(h_{n,v}\) and magnetizations \(m_n(v)=\langle\sigma_v\rangle_n\). Introduce one ghost vertex \(\mathfrak g\) with incident couplings \(h_{n,v}\). The spin field law is the zero-field enlarged model conditional on ghost spin \(+1\), so \(m_n(v)\) is the FK probability of \(v\leftrightarrow\mathfrak g\). Assume \(m_n(0)>0\) eventually and
\[
 h_{n,v}=o(m_n(0))\qquad\text{for every fixed }v.
 \tag{16}
\]
Then \(m_n(x)/m_n(0)\to1\), and the law of the local lattice edges given \(x\leftrightarrow\mathfrak g\) converges to \(\mathcal I_x\). In addition, for every fixed odd set of sites \(A\) and any fixed finite lattice edge set \(H_0\) with \(\partial H_0=A\triangle\{0\}\),
\[
 \frac{\langle\prod_{v\in A}\sigma_v\rangle_n}{m_n(0)}
 \longrightarrow \alpha_0(w_{H_0}), \tag{17}
\]
using critical couplings in \(w_{H_0}\). This equals the limit of \(\langle\sigma_A\sigma_z\rangle_{K_c}/G(z)\) for a single distant \(z\), by (3). The expression is independent of the chosen edge set.

Indeed choose slowly growing cubes \(W_n\) whose total field is \(o(m_n(0))\). Each ghost edge has probability at most \(1-e^{-2h_{n,v}}\le2h_{n,v}\) of being open. Conditioning all ghost edges in \(W_n\) closed recovers the model with the corresponding fields deleted and changes any joint event probability by \(o(m_n(0))\). Apply the singleton theorem with the ghost as target after deletion. For (17) use (3) directly on this modified network with source pair \(0\mathfrak g\). Reinstating the deleted fields changes any bounded spin product mean by at most twice their sum by differentiation. Both conclusions follow.

In particular (16) holds for a uniform positive field \(h_n\to0\) on the lattice and \textbf{any} \(K_n\to K_c\). Compare \(m_n(0)\) from below with the magnetization in any fixed free cube under the same field. After dividing by \(h_n\), the lower bound tends to its zero-field critical susceptibility at the root by finite-volume differentiation. These susceptibilities diverge on exhaustion by (2) and monotone convergence. The same proof works for uniform fields on the finite networks. For the infinite lattice use a diagonal free exhaustion with error \(o(m_n(0))\) for each required joint event and spin moment, as in Section~1. The ghost representation is understood by this exhaustion. At each fixed positive field an infinite lattice cluster avoiding the ghost almost surely cannot occur, since conditional edge-opening probabilities for ghost edges are at least \(\tanh h_n>0\). In particular one may approximate a ghost hit by local paths. Spin reversal treats uniform negative fields for the ratios of odd spin moments.

The corresponding result holds in the ordered plus phase at zero field,
\[
 \lim_{K\downarrow K_c}
 \frac{\langle\sigma_A\rangle_{K,0+}}{m(K,0+)}
 =\alpha_0(w_{H_0})\in(0,\infty).
\]
Indeed along any sequence \(K_n\downarrow K_c\) with \(K_n>K_c\), choose positive uniform fields below \(1/n\) approximating numerator and denominator to error at most \(m(K_n,0+)/n\) by the definition of the right-hand state. Then apply (17). The limiting toggle has a strictly positive minimum and a finite maximum on its fixed window. Lebowitz \cite[Lemma 3, (17)]{Leb} gives comparison up to constants, and Gruber and Lebowitz \cite{GL} discuss common critical indices. Here a single limit identifies the ratio for the joint field approach, the plus limit and the critical distant-spin insertion. The ordered limit in \(d\ge3\) already follows from \cite{H}. In fact for \(t_e=\tanh K_e>0\), let \(f_e\) take the values \(1/t_e\) on open edges and \(-1\) on closed edges. Given spins its mean is \(\sigma_u\sigma_v\) on \(e=uv\). Write \(F_{H_0}=\prod_{e\in H_0}f_e\). Conditional independence of edges given spins, followed by averaging the two endpoint spins given FK, gives
\[
  \phi\left(\prod_{e\in H_0} f_e\ \middle|\ 0\leftrightarrow z\right)
   =G_D(A\triangle\{z\})/G_D(0z).
\]
Use the wired boundary as \(z\), take the thermodynamic limit above critical coupling, then use \cite{H} on the infinite-cluster conditioning. At the first limit a hit has probability tending to \(m(K,0+)\), also the bulk percolation probability by free/wired equality. For cylinders use a fixed intermediate shell as an upper approximation to the hit, apply also to the complementary cylinder, and then enlarge the shell. In the critical plane with plus boundary, Gheissari, Hongler and Park \cite[Theorem 1.2]{GHP} give explicit normalized spin-antisymmetric correlations and a first correction. To see the overlap, write an odd spin product as the root spin times products of adjacent spin pairs and expand in centred edge variables. Our result identifies a common limit along arbitrary positive-field paths on locally convergent networks.

The smallness of a local field relative to the magnetization matters. Start with uniform \(h_n\downarrow0\) at \(K_c\), writing \(m_n\) for its magnetization. At 0 add a field with hyperbolic tangent \(c m_n\), \(c>0\) fixed. Exact single-site reweighting gives
\[
 \frac{m_n^{\rm new}(x)}{m_n^{\rm new}(0)}
 =\frac{1+c\langle\sigma_0\sigma_x\rangle_n}{1+c}
 \longrightarrow\frac{1+cG(x)}{1+c}.
\]
This limit differs from one for any fixed \(x\ne0\). Here \(m_n\to0\) and the two-point limit follows from critical uniqueness. This example rules out replacing (16) by a general big-O bound of the same order.

\subsection{FK capacity and scope}

For a fixed finite nonempty \(A\), the ratio \(\phi_n(A\leftrightarrow T_n)/p_n(0)\) tends to the critical FK capacity of \(A\) defined by Cai, Guo, Li and Zeng \cite[Theorem A.1 and Corollary A.6]{CGLZ}. Indeed for every nonempty \(S\subset A\) condition on a hit from \(a\in S\). The chance all members hit is bounded below by the chance all connect to \(a\) inside \(Q_M\) and above by the chance all reach \(\partial Q_M\) for targets escaping that box. First take the local limit, then enlarge \(M\). Uniqueness of the infinite FK cluster under \(\mathcal I_a\) (\cite[Section 6]{H} for \(d\ge3\), and the planar argument below) makes both limits \(\mathcal I_a(a\leftrightarrow b\ \forall b\in S)\). Inclusion--exclusion and (1) give the same capacity expression as for a distant singleton. This consequence uses only uniqueness for the point construction. It has no role in the proof of (1).

In the plane, critical square-lattice FK is self-dual and has no infinite dual-open cluster by \cite[Theorems 2--3]{DST}. Consequently each fixed cube is almost surely surrounded by a primal open circuit, by the planar circuit versus dual crossing alternative on enlarging annuli. The IIC dominates the critical law on increasing cylinders by positive association and local convergence, so it inherits the surrounding-circuit property, first fixing the outer radius and then sending it to infinity. Any two infinite clusters meeting a common fixed cube must meet the same surrounding circuit. Taking a countable union over radii proves uniqueness.

\section{All local limits for a weak nonuniform field}

The example in Section~8.1 raises a converse question. Which local edge laws occur if a field at a fixed site can be as large as the magnetization? Use the same finite networks and nonnegative fields as in Section~8.1, and assume only \(s_n=m_n(0)>0\) with \(s_n\to0\). Let \(P_v\) be critical FK conditioned on \(0\leftrightarrow v\), with \(P_0\) the unconditioned law, and \(P_\infty=\mathcal I_0\). Without conditioning, critical uniqueness gives the ordinary critical FK law in the limit, as the proof below shows. We observe the lattice edges under the condition \(0\leftrightarrow\mathfrak g\).

\begin{theorem}[Classification of weak fields]\label{fields} Passing to a subsequence if necessary, let \(h_{n,v}/s_n\to b_v\) at each fixed \(v\). Then
\[
  w_v=G(v)b_v,\qquad w_\infty=1-\sum_{v\in\mathbb Z^d}w_v\ge0,
 \qquad
  \phi_n(\cdot\mid0\leftrightarrow\mathfrak g)
     \ \longrightarrow\ \sum_{v\in\mathbb Z^d}w_vP_v+w_\infty P_\infty .
 \tag{18}
\]
The representation is unique. Every probability vector on the indicated countable set occurs even for homogeneous critical couplings in increasing free cubes. In particular (16) is necessary and sufficient for the unmodified IIC limit under \(s_n\to0\).

\end{theorem}

\paragraph{Proof of Theorem 2.} In the enlarged zero-field graph, Griffiths gives
\(s_n\ge G_{D_n}(0v)m_n(v)\ge G_{D_n}(0v)\tanh h_{n,v}\), with \(D_n\) the field-free network. The first factor tends to \(G(v)>0\) by Section~2. Thus all fixed fields are \(O_v(s_n)\) and diagonal extraction is legitimate. In each fixed window, the spins converge locally to the unique critical state. Indeed every subsequential limit satisfies the critical local specifications there by convergence of the local couplings and fields. This also applies if any of the fields are reduced by arbitrary factors in \([0,1]\).

\textbf{Response to the local part of the field.} For a fixed finite set \(W\) let a superscript \(-W\) denote deletion of just its fields. For every fixed odd observable \(U\), meaning a function of finitely many spins changing sign under a global spin flip, interpolation and the preceding convergence give
\[
 \frac{\langle U\rangle_n-\langle U\rangle_n^{-W}}{s_n}
 \ \longrightarrow\ \sum_{v\in W} b_v\langle U\sigma_v\rangle_c .
 \tag{19}
\]
The subscript \(c\) denotes the zero-field critical state. The derivatives are covariances, with convergence uniform in the interpolation parameter by the preceding subsequence argument. Equivalently, restore one field at a time. If \(\langle\cdot\rangle_-\) and \(\langle\cdot\rangle_+\) refer to the states immediately before and after restoring the field at \(v\), then
\[
 \langle U\rangle_+-\langle U\rangle_-=
 \tanh h_{n,v}\big(\langle U\sigma_v\rangle_--\langle U\rangle_+\langle \sigma_v\rangle_-\big).
\]
This follows by multiplying the spin weights by \(1+\sigma_v\tanh h_{n,v}\) and normalizing. Divide by \(s_n\) and sum over \(W\) to obtain (19). Use \(U=\sigma_0\) and nonnegativity of the remaining magnetization to obtain \(\sum_v w_v\le1\). For any odd monomial \(\sigma_A\), choose a fixed path collection \(H\) as in Section~8.1. The Edwards--Sokal identity bounds
\(\left|\langle\sigma_A\sigma_v\rangle_c\right|\le \|F_H\|_\infty G(v)\) with \(F_H=\prod_{e\in H}f_e\). This yields absolute convergence for every odd \(U\) by finite expansion.

Choose increasing cubes \(W_n\) growing sufficiently slowly that (19), with its finite sum, holds with error tending to zero simultaneously for each of the countably many fixed odd monomials, including \(\sigma_0\). This is a diagonal choice with each cube first held fixed. The remaining origin magnetization divided by \(s_n\) tends to \(w_\infty\). If \(w_\infty>0\), use Section~6 with the remote ghost in the network with the fields of \(W_n\) removed. If \(w_\infty=0\), the remaining odd monomial divided by \(s_n\) tends to zero by the same uniform Edwards--Sokal bound, including the case of zero remaining magnetization. Restoring the fields gives
\[
 \lim_n\langle\sigma_A\rangle_n/s_n
    =\sum_v b_v\langle\sigma_A\sigma_v\rangle_c+
      w_\infty P_\infty(F_H).
\]
For each finite set of lattice edges, products \(F_H\) over its subsets form a basis, since each factor takes two distinct values. The finite-network factors converge uniformly on that window to the critical ones. The identity of Section~8.1 thus gives (18) for every cylinder.

\textbf{Recovering the weights from the root cluster.} For a finite connected set \(S\ni0\), let \(E_S\) specify that the physical FK cluster of 0, ignoring all ghost edges, has vertex set exactly \(S\). This is a cylinder with positive critical probability. For \(v\) finite,
\(P_v(E_S)=\phi_c(E_S)1_{\{v\in S\}}/G(v)\), whereas \(P_\infty(E_S)=0\) by escape. Thus for the law \(\mu\) in (18),
\[
 \mu(E_S)/\phi_c(E_S)=\sum_{v\in S} b_v .
\]
For \(v=0\) choose a singleton. For \(v\ne0\) subtract the ratios for the vertices of a simple path from 0 to \(v\) and for the path stopped one step earlier. This recovers \(b_v\) uniquely. In fact, for every sufficiently large \(n\), the exact ratio of the conditioned to the unconditional probability of \(E_S\) is
\(\tanh(\sum_{v\in S}h_{n,v})/s_n\).
This is the usual cluster field formula \cite[Theorem 3 and Corollary 3]{CV}, also given for uniform fields in \cite[(22)]{CJN}. To see the normalization directly, hold all other edges fixed. A nonempty set of ghost edges from \(S\) merges the root cluster with the ghost exactly once. In units for which the empty choice has weight two, all nonempty choices together have weight
\[
 \prod_{v\in S}\big[1+(e^{2h_{n,v}}-1)\big]-1
 =e^{2\sum_{v\in S} h_{n,v}}-1 .
\]
The conditional probability of a ghost connection is the ratio of this weight to the total, giving the hyperbolic tangent above. These identities also force convergence of every normalized local field if the conditional law itself converges.

\textbf{Realization.} Truncate any given vector to a growing finite cube and place its entire remaining weight at one site tending to infinity outside that cube. For each such finite vector \(\tilde w\), take a much larger finite critical free box \(D\) and prescribe fields \(h_v=\epsilon\tilde w_v/G_D(0v)\) on its support. At fixed box, the zero-field derivative of \(m(0)\) with respect to \(\epsilon\) is exactly one. Choose the box sizes increasing to infinity and \(\epsilon\) at each stage small enough that \(m(0)/\epsilon\) tends to one and \(m(0)\to0\). At each fixed site the required normalized field then tends to \(w_v/G(v)\). Equation (18) finishes the construction and proves Theorem~2.\hfill\(\square\)

\section{Discussion}

Theorem~1 separates the probability of reaching a target from the geometry of a cluster that succeeds. A point, a surrounding surface and a collection of distant fragments may have very different hit probabilities yet give the same limiting edge statistics near the root.

\paragraph{Local perturbations and collective response.}
A small magnetization at the root can arise in two physically different ways. A field applied only at the root can polarize a cluster of any size. A weak uniform field acts on every spin in the cluster, so a large cluster has a greater chance of responding. At criticality the susceptibility diverges, and the contribution of every fixed neighbourhood to the normalized uniform-field response tends to zero. Theorem~2 tells us how much of each mechanism survives when the field varies in space.

In Section~8.1 we start with a uniform field giving root magnetization \(m\), then add a field \(b\ge0\) at the root alone. Write \(\Phi\) for the original law of the lattice edges and \(\Phi^*\) for that law conditioned on \(0\leftrightarrow\mathfrak g\). With \(t=\tanh b\), the new conditioned law satisfies the exact finite-volume identity
\[
 \Phi_{\rm new}^*=\frac{m}{m+t}\,\Phi^*+\frac{t}{m+t}\,\Phi .
\]
Indeed, with the ghost spin fixed plus, \(m\Phi^*(B)=\langle \sigma_0\mathbf 1_B\rangle\) for any lattice-edge event \(B\). The extra field reweights the joint spin and lattice-edge law by a factor proportional to \(1+t\sigma_0\). Applying this to the numerator and denominator of the conditioned probability gives the identity.

As the uniform field vanishes at criticality, choosing \(t=m\) gives equal weights to the incipient infinite cluster and ordinary critical FK. Thus a perturbation at a single site, itself tending to zero, can account for half the limiting response. The scale against which to compare the local field is the magnetization induced by the background field. 

For a general profile, (18) assigns the fraction \(G(v)b_v\) to each fixed site \(v\). The remainder \(w_\infty\) measures the collective response from distances escaping every fixed window. It is also the probability that the root cluster is infinite under the limiting conditioned law, since every finite-point law is absolutely continuous with respect to critical FK. Probabilities of finite root-cluster shapes recover the individual local weights.

For fixed observation windows we also obtain limiting ratios of odd spin observables. The results determine neither the magnitude of the magnetization nor a critical exponent.

\paragraph{Lean companion.}
The Lean~4 companion~\cite{HK} verifies parts of the argument. The main formal result, \texttt{ShellLimit.identify}, derives equality of the extracted measures from the shell tests, recovery limits and reflection covers. Other results include the labelled switch at a fixed total, the shell moment calculation, the finite exploration estimates and their limiting consequences. For Theorem~2 they verify the passage from local response limits to a countable mixture, the ghost connection formula for a fixed cluster, recovery of the weights and the limiting construction from finite-box derivatives. The files take the model-specific probability identities and estimates as hypotheses where indicated. In particular the construction of the lattice measures, the geometric reflection argument, the compactness inputs for the shell tests and the finite spin identities are justified in the text. Neither theorem has been formalized end to end.

\paragraph{Author contributions and use of AI.}
K. H\"ubner directed the project. OpenAI Codex was used extensively to develop arguments, search for prior work, draft and revise the text, implement Lean proofs and run internal checks. This manuscript is primarily AI-generated. Internal checks do not constitute independent peer review.

\end{document}